\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.075in]{geometry}
\usepackage{xcolor}
\definecolor{navy}{HTML}{16475A}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdfauthor={Junho Yeo},pdftitle={Matúš Inequalities and Book Extensions in Polymatroid Rank Completion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Ing}{\mathrm{Ing}}
\newcommand{\MA}{Mat\'u\v{s}}
\newcommand{\PP}{\mathcal P}
\newcommand{\JJ}{\mathcal J}
\newcommand{\FF}{\mathcal F}
\newcommand{\NN}{\mathbb N_{>0}}
\newcommand{\ind}{\mathbf1}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\cl}{\operatorname{cl}}
\begin{document}
\title[Mat\'u\v{s} inequalities and book extensions]{Mat\'u\v{s} Inequalities and Book Extensions\\ in Polymatroid Rank Completion}
\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{January 1, 2027 (v1.1)}
\begin{abstract}
How many pages must a polymatroid book have before the minimum cost of completing its base table reaches the all-orders value? On five labels the first exact cap for the book inequalities can be any integer $m\ge2$ ($m+1\ge3$ pages), or no finite cap may suffice, even when the optimal costs for every independent selection of orders from two \MA{} series are fixed. We construct rational tables of total rank 17 with one charged coordinate and, for finite $m$, input length $\Theta(\log m)$. Assuming the four-variable book criterion conjectured by Csirmaz (necessity by Csirmaz; sufficiency by a recent unrefereed Lean~4 formalization of Donley), one prescribed three-label spine, separate extensions over every spine, and all grouped book inequalities give exactly the same cost at every cap in this family, so the same prescribed page counts apply to actual books. Five labels are necessary for failure of finite exactness with an attained limiting cost strictly below the Ingleton optimum, unconditionally for the inequality hierarchies and under the four-variable criterion for book extensions. We also determine the effect of selecting individual shapes and give a graph projection on which the two inequality hierarchies agree at every common cap.
\end{abstract}
\maketitle
\enlargethispage{3pt}

\section{Introduction}
On a five-label rank table, fix 28 nonempty coordinates, leave two free, and measure the absolute change of the remaining coordinate. Test both \MA{} series through order three and add the full triangular book inequality of \emph{every} size. In our first example the least change is $41/252$. Now take the triangle with rows of lengths $3,2,1$ and remove its top cell. The resulting five-cell inequality raises the minimum to $42/252=1/6$, the value obtained by imposing the entire book hierarchy.

The extra cell weakens the inequality at the decisive grouping. More generally, rows indexed by different shapes can distinguish rank tables whose minimum costs agree for \emph{every} choice of orders from the two \MA{} series. This remains true when the two order sets are chosen independently, may be infinite, and may be empty. Our aim is to quantify the information lost when only the optimum values are retained. The distinction survives a change from testing inequalities to constructing extensions: both lower bounds come from a single spine, while under the four-variable book criterion an optimal table admits extensions over every spine separately.

A polymatroid on $E$ is a real function $H$ on its subsets, normalized by $H(\varnothing)=0$, increasing under inclusion and submodular. A rank completion fixes $H$ to a reference $H^0$ on specified coordinates and minimizes
\[
  \max_{S\in\mathcal C}|H(S)-H^0(S)|
\]
over the remaining ranks, where $\mathcal C$ is a nonempty set of charged coordinates disjoint from the fixed ones. Other coordinates are free. We may also impose specified linear equalities. A \emph{competitor} is a polymatroid $H$ with $H=H^0$ on the fixed coordinates that satisfies the specified linear equalities; these are the \emph{background constraints}. The \emph{input} consists of the values of $H^0$ on the fixed and charged coordinates. Throughout, every selected inequality is imposed on all ordered groups with arbitrary common conditioning.

We use infima in general, writing minimum whenever attained. Write $D(\PP,\JJ)$ for the optimal cost when the two \MA{} series have respective order sets $\PP,\JJ\subseteq\NN$. Write $d_n$ for the two prefixes through order $n$, $b_n$ for book cap $n$ (that is, $n+1$ pages), and $d_{\Ing}$ for the optimal cost with Ingleton inequalities alone beyond the background constraints. The subscript $\infty$ means the intersection of all finite levels. A cap is \emph{exact} for a hierarchy if its cost equals the limiting cost, for example $b_n=b_\infty$. The minimum for the infinite system can be attained by a rank table even if no finite cap is exact. Section~\ref{sec:tests} specifies the systems. We write $e_n(\mathcal S)$ for the cost of requiring an $(n+1)$-page polymatroid book separately over every spine in $\mathcal S$, and $e_n$ when all spines are required. Each book consists of copies of the base table that share the spine and are mutually independent conditional on it (Section~\ref{sec:extensions}).

Put $\delta=1/6$, $a_s=\delta(1-1/s)$ for $s\in\NN$, $a_\infty=\delta$, and $a_{\sup\varnothing}=0$.

\begin{theorem}\label{thm:main}
For each $m\in\{2,3,\ldots\}\cup\{\infty\}$ there is a rational reference polymatroid on $E=\{X,C,D,Y_1,Y_2\}$ with the following properties. Fix all nonempty ranks except $CD,CDY_1,CDY_2$ and charge only $CD$. The 28 fixed ranks include $H(E)=17$. Then
\[
 D(\PP,\JJ)=a_{\sup(\PP\cup\JJ)},\qquad
 d_\infty=b_\infty=\tfrac16,\qquad d_{\Ing}=\tfrac56.
\]
For $S_0=\{X,Y_1,Y_2\}$ we have $b_n\le e_n(\{S_0\})\le e_n$ at every cap, including infinity. Assuming the four-variable book criterion \cite[Conjecture~9]{book} (necessity is \cite[Theorem~10]{book}; sufficiency is supplied by the unrefereed Lean~4 formalization \cite{donley}), we have $e_n(\{S_0\})=e_n=b_n$ at every cap, including infinity. For finite $n$, $b_n=b_\infty$ if and only if $n\ge m$. For finite $m$ the input has binary length $\Theta(\log m)$ in reduced rational encoding.

In contrast, on at most four labels let $v_n$ denote $d_n$ or $b_n$, or, under the same four-variable criterion, $e_n(\mathcal S)$ for a fixed spine collection. If $v_\infty$ is attained and $v_\infty<d_{\Ing}$, then $v_n=v_\infty$ for some finite $n$.
\end{theorem}

The coordinate positions stay fixed while the reference values vary. In particular, no polynomial in the binary input length bounds all finite first exact caps. The construction uses two four-label calculations. The first determines all \MA{} values. The second imposes a stricter bound for a two-row shape. To charge only one rank, we use submodularity to control two uncharged ranks and a linear rank construction to attain the resulting bounds simultaneously. Sections~\ref{sec:construction}--\ref{sec:sharp} establish the inequality optima without using a characterization of book extensions. Section~\ref{sec:extensions} proves the extension and minimum-label assertions.

Section~\ref{sec:graph} gives a contrasting, computer-assisted example. For a projection associated with $\Gamma_{63}$, the common minimum at every cap $n\ge12$ is
\[
 d_n=b_n=\frac1{14}-\frac4{21n}.
\]
The units are rank displacements. There is no conclusion here about the optimal information ratio of a secret-sharing scheme. Appendix~\ref{app:shapes} treats arbitrary selections of shapes. Appendix~\ref{app:stability} determines the leading term of the local modulus of continuity at the zero-parameter input for the entire sequence $(b_n)$ within our parameter family. In Appendix~\ref{app:query}, a different family has identical histories up to any prescribed finite cap and gives an impossibility result for procedures with access only to scalar optima.

\subsection{Relation to earlier work}
\MA{} introduced infinite families of information inequalities in \cite{matus}. We use the two series displayed in \cite[Remark 4]{mr}. Csirmaz's book inequalities \cite[Definition 8]{book} include these series after reordering the arguments. The full-triangle coefficients already occur in Dougherty, Freiling and Zeger \cite[Theorem 10]{dfz}, with index $n+1$, and in \MA{} and Csirmaz \cite[display preceding (13)]{mc}. We derive the coefficients from the defining sum to keep the cap convention explicit. Csirmaz \cite[Theorem~2]{csrs} states the same family with the index of \eqref{eq:moments}. It keeps a planar projection of the closed four-variable entropy region above a curve of order $x/\log(1/x)$ \cite[Lemma~3]{csrs}; this is one half of the proof presented there that the region is not semialgebraic. For five variables, Csirmaz and Csirmaz \cite[Theorems~11 and~16]{cc5} derive two infinite families from $n$ conditionally independent copies of a pair of variables. The first family is indexed by the down-sets of the triangles $D_n$ of Section~\ref{sec:tests} \cite[Definitions~3 and~4]{cc5}, and only down-sets whose row lengths or column heights are strictly decreasing can give a row not implied by the remaining rows \cite[Corollary~20]{cc5}. The shapes $\Sigma_m$ in \eqref{eq:shape} are of this kind. Their $n$-copies have a two-element spine and one uncopied variable; our five-label books copy two labels over a three-label spine, and we do not address their completeness conjecture \cite[Section~10]{cc5}.

The reciprocal term in an individual row is also classical. In \cite[(80) and the proof of Theorem~12]{dfz}, two vanishing conditional mutual informations leave a single correction divided by the order for both series. Chan and Grant \cite[Proposition~3, Theorem~3 and Lemma~2]{cg} write one of the series as a family of lines in a normalized plane and optimize over the order. Kaced and Romashchenko \cite[Corollary 1, Theorems 3 and 6]{kr} derive conditional implications for almost entropic points from the series of \MA{} and show obstructions to finite unconditional proofs. Matveev and Romashchenko \cite[Theorems~A--C]{mr} make these implications quantitative: if the informations assumed to vanish have relative size $\epsilon$, the Ingleton inequality holds up to a relative error $O(\sqrt\epsilon)$ under either pair of conditions, and $O(\epsilon\log\epsilon^{-1})$ when all four corrections in $A$ and $B$ are small. Csirmaz \cite[Theorems~8 and~10]{csstab} proves these bounds without tropical probability spaces and with explicit constants, and \cite[Theorem~11]{csstab} adds an infinite family for the sum of two Ingleton expressions. Those results concern almost entropic points with the order chosen against the size of the corrections; here the corrections are fixed by the table and the order is truncated, and Appendix~\ref{app:stability} recovers the rate $r\log(1/r)$ in this setting. These results motivate a different question about optimization on partial tables. We prescribe the first exact book cap while fixing the response to all independent order selections, the total rank, and both limiting costs. Csirmaz \cite[Conjecture 9, Theorem 10]{book} proposed a characterization of four-variable extensions and proved necessity. For two pages the characterization is a theorem of \MA{} \cite[Theorem~7]{book}, and Csirmaz verified sufficiency by computer up to nine pages \cite[Section~IV]{book}. Sufficiency for every number of pages is supplied by Donley's Lean~4 formalization \cite{donley}, an unrefereed Zenodo software deposit (version 1.7.0, 21 December 2026) whose derivations and Lean code were produced with AI systems and for which independent human expert review and peer review remain pending. We use this four-variable result on the summands of a five-label optimizer, not on the original table. Our extension result neither presupposes nor establishes an entropic realization.

\section{Grouped inequalities}\label{sec:tests}
Juxtaposition denotes union. Given $K,G_a,G_b,G_c,G_d\subseteq E$, including empty, overlapping or repeated groups, define the rank on four formal labels by
\[
 h(J)=H\left(K\cup\bigcup_{i\in J}G_i\right)-H(K).
\]
We denote this substitution by $(G_a,G_b;G_c,G_d\mid K)$. Write $h(a\mid c)=h(ac)-h(c)$ and $I(a;b\mid c)=h(ac)+h(bc)-h(c)-h(abc)$, omitting an empty conditioner. For a polymatroid $H$, all such informations are nonnegative. Put
\begin{align*}
 \Delta &= I(a;b\mid c)+I(a;b\mid d)+I(c;d)-I(a;b),\\
 (P,Q,R)&=(I(a;b\mid c),I(a;c\mid b),I(b;c\mid a)),\\
 A &= Q+R,\qquad B=I(a;d\mid b)+I(b;d\mid a),\qquad T_s=s(s+1)/2 .
\end{align*}
We call $\Delta$ the \emph{gap} and $(P,Q,R)$ the \emph{correction triple}. Swapping $a,b$ exchanges $Q,R$. Swapping $c,d$ exchanges $A,B$. Both swaps leave $\Delta$ unchanged.

The Ingleton test \cite{ingleton} is $\Delta\ge0$. It holds for ranks of subspaces over a common field, also under grouping and conditioning. Indeed, after quotienting by the conditioning span, let $V$ be the intersection of the first two subspaces. Then $I(a;b)=\dim V$ and $I(a;b\mid c)\ge\dim V-\dim(V\cap V_c)$, with the analogous bound for $d$. Finally $\dim(V\cap V_c)+\dim(V\cap V_d)\le\dim V+I(c;d)$.

For $j\in\{P,Q,R\}$ put
\[
 M_s[j]=s\Delta+j+T_s(P+Q+R-j).
\]
For $D(\PP,\JJ)$ impose $M_s[P]\ge0$ at orders $s\in\PP$ and $M_s[Q],M_s[R]\ge0$ at $s\in\JJ$. We call these the principal and cross tests, respectively. For the book system put
\[
 D_n=\{(k,l)\in\mathbb Z_{\ge0}^2:k+l<n\},\qquad
 w_{kl}=\binom{k+l}{k}.
\]
A shape is a nonempty finite down-set in the nonnegative quadrant, meaning that every coordinatewise smaller cell is included. Write
\[
 (M_J,Y_J,Z_J)=\sum_{(k,l)\in J}w_{kl}(1,k+1,l),
\]
and call $M_J$ the \emph{mass} of $J$. The system of \emph{full book cap} $n$ (or simply book cap $n$) consists of all cross tests through $n$ and the rows
\begin{equation}\label{eq:book}
 P+M_J\Delta+Y_JA+Z_JB
 =P+\sum_{(k,l)\in J}w_{kl}\bigl(\Delta+(k+1)A+lB\bigr)\ \ge 0
 \qquad(\text{shape } J\subseteq D_n).
\end{equation}
These are the two lists in \cite[Definition 8]{book} for $n+1$ pages. In the second list reorder the formal labels so that its distinguished pair comes first. The full triangle $D_n$ has moments $(M_{D_n},Y_{D_n},Z_{D_n})=(C_n,Y_n,Z_n)$, where
\begin{equation}\label{eq:moments}
 (C_n,Y_n,Z_n)=(2^n-1,\ n2^{n-1},\ (n-2)2^{n-1}+1).
\end{equation}
Indeed, diagonal $k+l=i$ has weight $2^i$ and both coordinates have weighted mean $i/2$.

\begin{lemma}\label{lem:transfer}
At a fixed tuple, all shape rows of cap $n$ are equivalent to
\[
 \sum_{(k,l)\in D_n}w_{kl}\pos{-\Delta-(k+1)A-lB}\le P,
 \qquad [z]_+=\max(0,z).
\]
In particular $d_n\le b_n$. If a $d_n$ optimizer satisfies $\Delta+A+B\ge0$ at every tuple, then $d_n=b_n$. The same assertions hold at infinity.
\end{lemma}
\begin{proof}
The negative summands of \eqref{eq:book} form a down-set because $A,B\ge0$. If there are none, $P\ge0$ suffices. A horizontal segment of length $s$ gives $M_s[P]$ exactly. Under the extra hypothesis every cell with $l\ge1$ contributes nonnegatively. At infinity take increasing finite triangles.
\end{proof}

\begin{lemma}\label{lem:reduce}
\textup{(i)} Let $z\notin K$ belong to at least two of the groups $G_a,G_b,G_c,G_d$. For every polymatroid $H$, replacing $K$ by $K\cup\{z\}$ does not increase $\Delta$, $P$, $Q$, $R$, $I(a;d\mid b)$ or $I(b;d\mid a)$.

\textup{(ii)} Consequently, any inequality $\lambda\Delta+\sum_r\mu_r I_r\ge0$ with $\lambda,\mu_r\ge0$ (where each $I_r$ is one of these six conditional informations) that fails at some tuple also fails at a tuple whose four groups are nonempty and pairwise disjoint outside $K$. In particular, this holds for every Ingleton, \MA{} and book test, and simultaneous violations at a finite family of polymatroids persist under the same step. On four labels this requires four distinct singletons and no conditioning.
\end{lemma}
\begin{proof}
For \textup{(i)}, we use the overlap reduction for Ingleton \cite{guille} and track all six corrections. Suppose $z\notin K$ occurs in two groups, and add $z$ to $K$. For membership in the pairs $a,b$ or $c,d$ or $a,c$, respectively, the old gap minus the new one is
\[
 h(z\mid cd),\qquad h(z\mid a)+h(z\mid b)-h(z\mid ab),\qquad I(z;d\mid b).
\]
These identities follow by expansion with $z$ treated as an additional singleton under the old conditioning, and allow further memberships. The quantities are nonnegative for every polymatroid $H$. Symmetry handles the remaining pairs. Each of the six correction informations uses three of the four groups, hence contains $z$ in its conditioning group or in an argument. In the first case there is no change; in the second, the chain rule shows that it can only decrease.

For \textup{(ii)}, iterate \textup{(i)} until the effective groups are pairwise disjoint outside $K$; since each step applies to the same tuple across any finite family of polymatroids, simultaneous violations are preserved. If the first or second group is empty the gap reduces to $I(c;d)$; if the third or fourth is empty the gap is one conditional information. All six corrections are nonnegative, so a violation requires four nonempty groups.
\end{proof}

\section{A completion with one charged rank}\label{sec:construction}

For a set $T$, write $r_T(S)=\ind_{\{S\cap T\ne\varnothing\}}$. It is the linear rank obtained by placing one common coordinate on $T$. On $\{X,Y,C,D\}$ put
\[
 e(S)=\ind_{\{S=CD\}},\qquad
 R_0(S)=\min(1,|S|)+\min(3,|S|),\qquad W=R_0+e .
\]
Here $W$ is the exceptional polymatroid in \cite[(8)]{mc}. Its singletons have rank 2, its pairs have rank 3 except for $CD$ of rank 4, and all larger sets have rank 4. Raising $CD$ by one preserves monotonicity. In an elemental submodularity square the slack can decrease only when $CD$ is at the bottom or top, and the original slack there is one. Thus $W$ is a polymatroid. Sums of coverage ranks and this exceptional rank are combined in the same way at the end of \cite[Section~8]{cc5}, where they realize arbitrary nonnegative values of the two correction sums and of the violation on five variables.

Set $u=2/3$. Take real parameters
\[
 0\le\tau\le1/2,\qquad 0\le\alpha\le\beta,\qquad
 \alpha+\beta\le u,\qquad
 (c_1,c_2,c_3)=(\delta,\delta+\tau,1/2-\tau).
\]
Define three sums of coverage ranks by
\begin{align*}
 U_1&=\delta(r_{XYD}+r_{YD}),\\
 U_2&=u(r_{XYC}+r_{XYD})+\alpha r_{YC}+\beta r_{YD},\\
 U_3&=u(r_{XYC}+r_{XYD}+r_{YC}+r_{YD}).
\end{align*}
The maps $p_i$ from subsets of $E$ to subsets of $\{X,Y,C,D\}$ retain $X,C,D$. For $i=1,2$ they include $Y$ exactly when $Y_i$ is present. The map $p_3$ includes $Y$ if either copy is present. For $x\in\mathbb R^3$ put
\begin{equation}\label{eq:H}
 H_x=\sum_{i=1}^3 (c_iR_0+x_i e+U_i)\circ p_i
       +(u-\alpha-\beta)r_{Y_2}+2\delta r_{Y_1Y_2}+\tfrac{25}3r_X.
\end{equation}
The reference $H^0=H_c$ is a polymatroid. Indeed, each $p_i$ preserves unions and maps intersections into intersections of images, which suffices by monotonicity. Its full rank is
\[
 4(5/6)+2\delta+2u+4u+u+2\delta+25/3=17 .
\]
The last modular term serves only to normalize this total. Every grouped score on a pullback is the original score on the image groups with the image conditioner.

\subsection{Necessary inequalities for every completion}
We call the three summands indexed by $i=1,2,3$ in \eqref{eq:H} (and later \eqref{eq:split}) the first, second and third \emph{terms}, and the three tuples $(X,Y_1;C,D\mid Y_2)$, $(X,Y_2;C,D\mid Y_1)$ and $(X,Y_1Y_2;C,D)$ the \emph{designated tuples} (with \emph{designated gaps}). For $i=1,2$, the \emph{forward orientation} puts $C$ third and the \emph{reverse orientation} puts $D$ third; a \emph{placement} is one of the orderings of a tuple obtained by swapping $a\leftrightarrow b$ or $c\leftrightarrow d$. For a cell $(k,l)$ we call $(k+1)A+lB$ its \emph{threshold} and the left side of Lemma~\ref{lem:transfer} the \emph{deficit}.

Let $z_S=H(S)-H^0(S)$. The only variable coordinates of \eqref{eq:H} are
\begin{equation}\label{eq:free}
 z_{CDY_2}=x_1-c_1,\qquad z_{CDY_1}=x_2-c_2,\qquad
 z_{CD}=x_1+x_2+x_3-5/6 .
\end{equation}
This invertible affine parametrization covers all competitors, even if the summands in \eqref{eq:H} fail to be polymatroids. The reference has $I(X;Y_i\mid CD)=0$ for both $i$. The exceptional rank is already full on $CD$, and the additional coverage terms give zero in these two informations. Since $XCD$ and $XCDY_i$ are fixed, every feasible competitor of cost at most $d$ satisfies
\[
 0\le I_H(X;Y_i\mid CD)=z_{CDY_i}-z_{CD}.
\]
Since $z_{CD}\ge-d$, the first two identities in \eqref{eq:free} yield
\begin{equation}\label{eq:transfer}
                 x_1\ge c_1-d,\qquad x_2\ge c_2-d .
\end{equation}

At the tuple $(X,Y_i;C,D\mid Y_j)$ with $\{i,j\}=\{1,2\}$, each other summand indexed by $p_k$ contracts to $c_k\min(2,|S\cap XCD|)$. Its exceptional indicator vanishes and every coverage set in $U_k$ meets the conditioner. The contracted rank has $Y_i$ as a loop and pairwise independent remaining labels. It contributes zero to the gap and corrections. The last three terms of \eqref{eq:H} are modular or zero after this substitution. Consequently $\Delta=-x_i$ and the correction triples are the first two rows below. The third row gives the corresponding calculation on the four-label term $c_3R_0+x_3e+U_3$ at $(X,Y;C,D)$.
\begin{equation}\label{eq:triples}
\begin{array}{c|cc}
 i &(P,Q,R)\text{ with }C\text{ third}&(P,Q,R)\text{ with }D\text{ third}\\ \hline
 1&(\delta,0,0)&(0,0,\delta)\\
 2&(u,0,\alpha)&(u,0,\beta)\\
 3&(u,0,u)&(u,0,u)
\end{array}
\end{equation}
To see the entries directly, both $R_0$ and $e$ have zero correction triples at this ordering. A coverage rank contributes one to $I(a;b\mid c)$ exactly when the supporting set contains $a,b$ and omits $c$. Each of the four types used here has zero $\Delta$ for first pair $XY$. The gap of $R_0$ vanishes for all six singleton pairs. In the expansion
\[
 \Delta=h(ab)+h(ac)+h(ad)+h(bc)+h(bd)
 -h(a)-h(b)-h(abc)-h(abd)-h(cd)
\]
the term $e$ contributes $-1$ for first pair $XY$ and $+1$ for the other five pairs.

Finally $(X,Y_1Y_2;C,D)$ without conditioning has gap $-\sum_i x_i$. Thus Ingleton forces $d\ge5/6$, attained at $x=0$ since $R_0$ is linear and the remaining summands are nonnegative multiples of linear ranks.

\subsection{Simultaneous upper witnesses}
For $0\le d\le\delta$ choose
\begin{equation}\label{eq:path}
 x_1=c_1-d,\qquad x_2=c_2-d,\qquad x_3=c_3+d .
\end{equation}
All displacements in \eqref{eq:free} equal $-d$. The third coefficient can exceed $c_3$, so polymatroidality needs proof. Put
\[
 L=R_0\circ p_1+R_0\circ p_2-R_0\circ p_3+2r_{Y_1Y_2}.
\]
This is a binary linear rank. In a basis $e_0,\ldots,e_5$ assign to $X,C,D,Y_1,Y_2$, in that order, the spans of the pairs
\[
 (e_0,e_1),\ (e_0,e_2),\ (e_0,e_3),\ (e_4,e_5),\
 (e_4+e_0,e_5+e_1+e_2+e_3).
\]
Over $S\subseteq XCD$ the ranks with zero, one and two copies are $R_0(S)$, $R_0(S)+2$ and $R_0(SY)+2$. Indeed the two copies together recover the pair $(e_0,e_1+e_2+e_3)$, which realizes the fourth label in $R_0$. These ranks agree with $L$.

Substitution gives the identity
\begin{equation}\label{eq:split}
 H_x=\sum_{i=1}^3(x_i W+U_i)\circ p_i+dL+2(\delta-d)r_{Y_1Y_2}
       +(u-\alpha-\beta)r_{Y_2}+\tfrac{25}3r_X.
\end{equation}
All coefficients are nonnegative. For the first three terms it suffices by Lemma~\ref{lem:reduce} to check distinct singletons on four labels. Only the first pair $XY$ can give a negative gap. The triples in \eqref{eq:triples} therefore serve for upper bounds too. The third term passes every test in the two hierarchies, since $x_3\le u$: in both orientations $A=B=u$, so $M_s[P]=M_s[R]=-sx_3+u+T_su\ge u(1+T_s-s)>0$, $M_s[Q]=-sx_3+2uT_s\ge us^2$, and every summand $-x_3+(k+1)u+lu$ in \eqref{eq:book} is nonnegative.

\subsection{The whole profile}
For $n\in\NN\cup\{\infty\}$ let
\[
 G_n(t)=\sum_{(k,l)\in D_n}w_{kl}\pos{t-(k+1)\alpha-l\beta},
 \qquad D_\infty=\mathbb Z_{\ge0}^2.
\]
Call the parameters \emph{admissible} when they satisfy the earlier range restrictions and
\begin{equation}\label{eq:admissible}
 \sup_{s\ge1}(s\tau-\alpha T_s)\le u-\delta,\qquad G_\infty(\tau)\le u .
\end{equation}
For finite $n$ let $t_n$ solve $G_n(t_n)=u$. There is a unique such number by continuity, unbounded growth and strict increase wherever $G_n$ is positive.

\begin{proposition}\label{prop:profile}
For admissible parameters,
\[
 D(\PP,\JJ)=a_{\sup(\PP\cup\JJ)},\qquad
 b_n=\max\{a_n,\delta+\tau-t_n\},\qquad b_\infty=d_\infty=\delta .
\]
\end{proposition}
\begin{proof}
At order $s$ the largest distinguished entry gives the smallest correction, since $T_s\ge1$. The first row of \eqref{eq:triples} forces $x_1\le\delta/s$ for either series, using $C$ third for the principal test and $D$ third for the cross test. This suffices for all placements of the first term: with $\Delta=-x_1$ and triples $(\delta,0,0)$ or $(0,0,\delta)$, the six expressions $M_s[j]$ are $-sx_1+\delta$ or $-sx_1+T_s\delta$, all nonnegative when $x_1\le\delta/s$. By \eqref{eq:transfer} the stated order response is necessary. Along \eqref{eq:path} at that cost, each selected $s$ has
\[
 s x_2\le s\tau+\delta\le u+\alpha T_s.
\]
This suffices in the second row of \eqref{eq:triples} for all placements, since $u\ge\beta\ge\alpha$. Equation~\eqref{eq:split} proves attainment also for unbounded or empty selections.

At book cap $n$ the first term needs only $x_1\le\delta/n$. With $C$ third all off-axis summands of \eqref{eq:book} are nonnegative for $x_1\le\delta$, and with $D$ third even the $(0,0)$ summand is nonnegative. For the second term Lemma~\ref{lem:transfer} gives the necessary bound $G_n(x_2)\le u$. In the reverse orientation transposing the cells raises each original threshold by $\beta-\alpha$, so the same bound suffices. Taking $d=\max\{a_n,c_2-t_n\}$ enforces both $x_1\le\delta/n$ and $G_n(x_2)\le u$. It also enforces all cross tests through $n$ on the second term: since $d\ge a_n$, we have $sx_2\le s\tau+\delta\le u+\alpha T_s$ for $1\le s\le n$ by \eqref{eq:admissible}, so $M_s[P]\ge0$, $M_s[Q]=M_s[P]+(T_s-1)u\ge0$, and $M_s[R]=M_s[P]+(T_s-1)(u-\alpha)\ge0$ with $C$ third (and similarly with $\beta\ge\alpha$ in place of $\alpha$ with $D$ third). This cost is at most $\delta$ because $t_n\ge\tau$. The same witness at $d=\delta$ works at every level. The all-order lower bound is $\sup_s a_s=\delta$.
\end{proof}

\section{Prescribing the first exact cap}\label{sec:sharp}
For $m=\infty$ take $\tau=0$ and $\alpha=\beta=\delta$. Then $t_n\ge\delta$ and $b_n=a_n<\delta$ for all finite $n$.

For finite $m\ge2$, take the least positive integer $h$ with $h(h+1)(h+2)\ge m(m+1)$ and put
\begin{equation}\label{eq:parameters}
 \tau=\frac1m,\qquad \alpha=\frac1{m(m+1)},\qquad
 \beta=\tau-\frac{2h+1}{3}\alpha-\frac1{3h(h+1)} .
\end{equation}
The purpose of $\beta$ is to put the residual deficit $\delta$ on a single row above the axis. The two adjacent integer tests defining $h$ give
$h\alpha<\tau-\beta\le(h+1)\alpha$. Hence
\[
 F(b)=\sum_{j\ge1}j[\tau-b-j\alpha]_+,\qquad
 F(\beta)=T_h(\tau-\beta)-\alpha h(h+1)(2h+1)/6=\delta .
\]
At $\beta_0=m\alpha/2$, summing through $\lceil m/2\rceil$ gives
\[
 F(\beta_0)=
 \begin{cases}
 (m+2)(m+4)/(48(m+1))&m\text{ even},\\
 (m+3)(m+2)/(48m)&m\text{ odd}.
 \end{cases}
\]
This is at least $\delta$, strictly for $m\ge3$. Since $F$ decreases strictly until it vanishes, $\alpha\le\beta_0\le\beta<\tau$. Thus $h\le\lceil m/2\rceil\le m-1$, $\alpha+2\beta\ge\tau$ and $\alpha+\beta\le u$. The maximum of $s\tau-\alpha T_s$ is $1/2$ at $m,m+1$ by first differences. The strictly positive contributions to $G_\infty(\tau)$ come precisely from
\begin{equation}\label{eq:shape}
 \Sigma_m=\{(k,0):0\le k<m\}\cup\{(k,1):0\le k<h\}.
\end{equation}
The rows contribute $1/2$ and $\delta$, respectively, and fit in $D_m$. Every earlier cap misses $(m-1,0)$. Thus \eqref{eq:admissible} holds and $t_n=\tau$ precisely for $n\ge m$. Proposition~\ref{prop:profile} gives the claimed cutoff.

All reference ranks lie in $[0,17]$ and have common denominator dividing $6m(m+1)h(h+1)$. For the lower bound, the fixed rank $H^0(XC)=43/3+\alpha$ has reduced denominator at least $m(m+1)/3$ because subtracting $43/3$ yields $\alpha$. The number of coordinates is fixed, proving the asserted binary length.

\begin{example}[Five cells versus all full triangles]\label{ex:five}
For $m=3$ the parameters are $(1/3,1/12,5/36)$ and $h=2$. The signed contributions to the deficit on the second designated tuple at $x_2=\tau$, multiplied by 36, are
\[
\begin{array}{c|rrr}
 l\backslash k&0&1&2\\\hline
 2&-1&&\\
 1&4&2&\\
 0&9&6&3
\end{array}
\qquad
36w_{kl}\bigl(\tau-(k+1)\alpha-l\beta\bigr)
=w_{kl}(12-3(k+1)-5l).
\]
The five positive cells sum to $24=36u$. The shape $\Sigma_3$ has moments $(6,11,3)$, so the second designated tuple forces
\[
 6x_2\le u+11\alpha+3\beta=2.
\]
Consequently $d\ge1/6$ even with this single placement. Adding $(0,2)$ gives moments $(7,12,5)$ and the weaker upper bound $x_2\le85/252$. In the notation of \cite{cc5}, the shape $\Sigma_3$ has coefficient triple $\langle6,5,3\rangle$ and the full triangle $D_3$ has $\langle7,5,5\rangle$; both are among the eleven facet-defining triples in generation three \cite[Table~3]{cc5}.

For a full triangle $D_s$ the more stringent orientation on the second term has bound $(u+\alpha Y_s+\beta Z_s)/C_s$, by \eqref{eq:moments}. The first three bounds are $3/4,41/108,85/252$. The next diagonal has mean threshold $\alpha+3(\alpha+\beta)/2=5/12$, above the third bound. Subsequent diagonal means increase, so the third bound is the global minimum by weighted averaging. For the first term, the corresponding bounds in both orientations are at least $2\delta/3$, since $(1+Z_s)/C_s\ge2/3$ and $Y_s\ge C_s$. Hence \eqref{eq:path} attains the minimum
\[
 \max\{a_n,1/2-85/252\}=\max\{a_n,41/252\}
\]
under all full triangles and both prefixes through $n$. At $n=3$ this gives $41/252$ as claimed.
\end{example}

\section{One spine determines the extension cost}\label{sec:extensions}
The two lower bounds in Proposition~\ref{prop:profile} appear to come
from different four-label problems. In the original table they use the
\emph{same} spine:
\[
  Y_2\cup XY_1=Y_1\cup XY_2=S_0,\qquad S_0=XY_1Y_2 .
\]
We show that imposing a book on this spine alone costs as much as
imposing a separate book on every spine.

\subsection{Books and a change of ground set}
For a polymatroid $g$ on $F$ and a spine $S\subseteq F$, form a ground set
with one copy of $S$ and $N$ disjoint copies of $F\setminus S$.
Write $\iota_i$ for the embedding of $F$ on page $i$, fixing $S$.
An $N$-page book is a polymatroid $\widehat g$ restricting to $g$ under
each $\iota_i$ and satisfying
\begin{equation}\label{eq:independence}
 \widehat g\left(S\cup\bigcup_{i=1}^N\iota_i(T_i)\right)
 =g(S)+\sum_{i=1}^N\bigl(g(S\cup T_i)-g(S)\bigr)
 \qquad (T_i\subseteq F).
\end{equation}
This agrees with \cite[Definition 2]{book}: the right side minus the
left side is nonnegative by submodularity, and nondecreasing in each
$T_i$ by diminishing returns. Thus equality for the complete pages
suffices; it follows by successively adjoining complete pages under
the independence condition of that definition. Conversely
\eqref{eq:independence} gives conditional independence of any two
disjoint unions of pages.

For a collection $\mathcal S$ of spines, let $e_n(\mathcal S)$ denote
the infimum completion cost when the \emph{same} base table must admit
an $(n+1)$-page book separately over each $S\in\mathcal S$.
The extensions need not agree off the base. Write $e_n$ for all spines.
At infinity require that one base table work for all finite page counts.
Equivalently, for each spine it admits a book on countably many pages,
with ranks defined on finite sets only. Indeed, take books of increasing
size. Each fixed finite set eventually occurs and its ranks are bounded by
the sum of the prescribed singleton ranks. A diagonal subsequence gives
limits on all finite sets. Every required inequality and equality involves
only finitely many coordinates and passes to the limit. Restriction gives
the converse.

\begin{lemma}\label{lem:change}
Let $g$ be a polymatroid on a finite set $F$, let $K\subseteq F$, let $p$ assign to every label of a finite set $E'$ a subset of $F$ (extended by unions), and let $S\subseteq E'$. If $g$ admits an $N$-page book on the spine $K\cup p(S)$, then
\[
             H(T)=g(K\cup p(T))-g(K)
\]
admits one on the spine $S$. For fixed $N,S$, the ranks admitting books form a convex cone containing every subspace rank.
\end{lemma}
\begin{proof}
In the old book contract the conditioner $K$. Map each copy of
$x$ on page $i$ to $\iota_i(p(x))$ and take unions of images.
For $x\in S$ the image is independent of $i$. The rank of a set of
new labels with union of images $U$ is
$\widehat g(K\cup U)-g(K)$. It is normalized and increasing.
Submodularity follows because images preserve unions and the image of
an intersection is contained in the intersection of images.
Restriction to one page gives $H$. With the new spine present, the old
spine is exactly $K\cup p(S)$ before adding the page contributions.
Equation~\eqref{eq:independence} for the old book with arguments $p(T_i)$,
after subtracting $g(K)$, gives that equation for the new book.
In particular, a page image may meet the old spine.

Nonnegative combinations of extensions on the same page ground preserve
both requirements. For subspaces let $V$ be the span on the spine and
choose a complement $U$ in the ambient space. Embed the arrangement on
each page in $V\oplus U^{\oplus N}$ using the same $V$ and the
corresponding copy of $U$. Modulo $V$ the page spans are in direct sum,
as required.
\end{proof}

\subsection{The four-variable input}\label{subsec:fourvar}
Write $\Delta_{xy}$ for the Ingleton gap $\Delta$ on four labels with first pair $\{x,y\}$ and the other two labels as second pair (it does not depend on the order inside either pair). For $N=n+1$ and spine $ab$ the first list in
\cite[Definition 8]{book} is exactly \eqref{eq:book}:
$k+l\le N-2$ means $k+l<n$. The empty shape adds only $P\ge0$.
The second list, in the original order $(a,b,c,d)$, reads
\[
 I(a;b\mid d)+s\Delta_{bd}
       +T_s\bigl(I(b;d\mid a)+I(a;d\mid b)\bigr)\ge0,
       \qquad 1\le s\le n .
\]
This is $M_s[Q]$ in order $(b,d,a,c)$; exchanging the first two
arguments of that new order exchanges $Q,R$. For a \emph{fixed}
spine the lists are taken with both original swaps $a\leftrightarrow b$
and $c\leftrightarrow d$, independently. Ranging also over the six
spines gives exactly our singleton tests in all orders.

By the \emph{four-variable book criterion} we mean the statement of \cite[Conjecture 9]{book}: for every real polymatroid on four labels and every $N\ge2$, the two lists with those swaps are necessary and sufficient for an $N$-page book on $ab$. Necessity is \cite[Theorem 10]{book}. For $N=2$ pages, sufficiency is a theorem of \MA{} \cite[Theorem 7]{book}, and Csirmaz verified sufficiency by computer up to $N=9$ pages \cite[Section IV]{book}. Sufficiency for arbitrary $N\ge2$ is not yet in the refereed literature; we invoke Donley's Lean~4 theorem \texttt{BookConjecture.conjecture9Literal} in \cite{donley} (version 1.7.0, 21 December 2026), an unrefereed Zenodo software deposit whose derivations and Lean code were produced with AI systems and for which independent human expert review and peer review remain pending. That theorem is stated for every $N\ge2$ and every real polymatroid on four labels, for books in the sense of \cite[Definition 2]{book}, which agrees with \eqref{eq:independence} by the remark following \eqref{eq:independence}; we rebuilt the archive locally in Lean~4.19.0 and verified that it depends only on the three standard axioms (see \texttt{lean/EXTERNAL-STATEMENT.md}). The dependence on sufficiency is confined to the extension upper bounds and the reduction of four-label extension feasibility to tests.
One- and three-label spines on four labels always work
\cite[Theorem 6]{book}; empty and full spines use a direct sum and
the original rank, respectively.

In particular $b_n\le e_n$ for every completion problem, using only
necessity. Indeed, for any groups apply Lemma~\ref{lem:change} with
$p(i)=G_i$ and spine $K\cup G_a\cup G_b$ to obtain a book for
the grouped rank over $ab$. Taking all orders supplies both lists.
On four labels the converse follows from the four-variable criterion; on
fewer labels there is no nontrivial spine condition.

\begin{theorem}\label{thm:extension}
For every admissible parameter triple of Proposition~\ref{prop:profile},
every collection $\mathcal S$ containing $S_0$, and
$n\in\NN\cup\{\infty\}$, we have
\[
       b_n\le e_n(\{S_0\})\le e_n(\mathcal S)\le e_n .
\]
Assuming the four-variable book criterion of Subsection~\ref{subsec:fourvar} (unconditionally for $n=1$ by \cite[Theorem~7]{book}),
\[
       e_n(\{S_0\})=e_n(\mathcal S)=e_n=b_n,
\]
and along \eqref{eq:path} with $0\le d\le\delta$, a book on $S_0$ exists
at cap $n$ exactly when $d\ge b_n$, in which case books exist on every spine.
\end{theorem}
\begin{proof}
First let $n$ be finite. Contract $Y_j$ in a book on $S_0$ and restrict to $X,Y_i,C,D$, for
$\{i,j\}=\{1,2\}$. Lemma~\ref{lem:change} gives a book over $XY_i$.
By necessity, the horizontal row of length $n$ for $i=1$ and the
shape rows for $i=2$ give $nx_1\le\delta$ and $G_n(x_2)\le u$.
These bounds and \eqref{eq:transfer} force cost at least
$\max\{a_n,c_2-t_n\}=b_n$ even without any other spine.

At $d=b_n$, Proposition~\ref{prop:profile} verified every cap-$n$
test on each four-label summand $x_iW+U_i$ \emph{before} pullback
in \eqref{eq:split}. The characterization therefore supplies books
on every image spine. Lemma~\ref{lem:change} pulls these back along
$p_i$ to any chosen spine of $E$. For example, if only $Y_1$ lies on
the spine among the two copies, $p_3$ sends every copy of $Y_2$ to
the shared $Y$. The remaining terms of \eqref{eq:split} are nonnegative
multiples of subspace ranks. Adding the books gives the desired
extension. The finite lower bounds tend to $\delta$ by Proposition~\ref{prop:profile}. The same construction at $d=\delta$ works at every finite
cap, proving the assertion at infinity. Convexity and affinity of
\eqref{eq:path} cover all intermediate displacements.
\end{proof}

\subsection{Finite determination and the fifth label}
We record a local criterion to explain the strict Ingleton comparison
in the minimum-label result. Here an attained limiting cost is assumed
finite. With just fixed and charged ranks, feasibility of the limiting
system implies attainment. Let $R$ be the union of the fixed and charged
sets. Restrict a minimizing sequence to $R$, retaining only requested
spines contained in $R$; restriction then deletes no spine labels.
On a bounded cost sublevel every retained singleton is bounded by an
observed rank and subadditivity bounds all joints. The inequality
constraints are closed. For each fixed page count book feasibility is
closed too, since the singleton bounds also bound every extension
coordinate. Thus a subsequential limit on $R$ satisfies all retained
conditions, including every required finite page count.

Lift this limit by mapping each label in $R$ to its singleton and each
omitted label to all of $R$, extending by unions. This preserves the
observed ranks and hence the cost. Grouped tests pull back to grouped
tests. A requested spine contained in $R$ keeps its book, while every
other requested spine maps to the full spine $R$, which admits a trivial
book. Lemma~\ref{lem:change} therefore supplies all requested extensions
on the original ground set.

\begin{proposition}\label{prop:local}
For either the two-prefix or the book-inequality hierarchy, if no
finite prefix is exact, then at every all-order optimizer some
disjoint nonempty effective groups have $\Delta=0$ and
$P+Q+R-j=0$ for some $j\in\{P,Q,R\}$.
On at most four labels, for $d_n$ or $b_n$---and, under the four-variable book criterion of Subsection~\ref{subsec:fourvar}, also for $e_n(\mathcal S)$---an attained limiting cost strictly less
than $d_{\Ing}$ implies a finite exact cap.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:reduce} we need only finitely many disjoint
placements, with orders and shapes still unrestricted.
At a negative gap, every tested series $M_s[j]$ has strictly positive
quadratic coefficient up to the factor $1/2$: otherwise $s\Delta+j$
eventually becomes negative. Suppose the stated degeneracy does not
occur at zero gaps. Then these coefficients are positive there too.
Positive gaps stay positive in a neighborhood, imposing no restriction
on polymatroids. At the remaining placements choose a common
neighborhood where $|\Delta|\le L$ and all the relevant
$P+Q+R-j$ are bounded below by some $\eta>0$. All sufficiently high
orders hold there since $T_s\eta\ge sL$ eventually.

For shape tests the horizontal rows, in both orientations, give
$A,B\ge\eta$. Every cell with $(k+l+1)\eta\ge L$ has nonnegative
contribution throughout the neighborhood. Intersecting any shape
with a sufficiently large $D_n$ leaves a down-set; if it is empty,
$P\ge0$ suffices. Thus a finite prefix implies every test locally.
If a cheaper completion passed this prefix, a short segment from the
optimizer toward it would stay in the neighborhood, preserve the
prefix by convexity and strictly reduce the cost, a contradiction.

Now suppose the ground set has at most four labels and the optimizer
costs less than $d_{\Ing}$. Some singleton gap is negative, so there
are exactly four labels. The other five gaps are strictly positive (compare \cite[Section~6, text before~(8)]{mc}, quoting \MA{} and Studen\'y): complementary gaps sum to four nonnegative
conditional informations, and intersecting pairs satisfy
\[
 \Delta_{ab}+\Delta_{ac}
 =I(a;b\mid c)+I(a;c\mid b)+I(b;d\mid a)+I(c;d\mid a).
\]
There are no zero gaps to consider. For $e_n(\mathcal S)$, under the four-variable criterion, use only
the singleton lists for the requested two-element spines. Each tested mixed series at a
negative gap still has positive leading coefficient; each tested shape
family still includes both orientations of its horizontal rows.
The same local argument applies to these lists, proving the result.
\end{proof}

For $m=\infty$ in Theorem~\ref{thm:main}, the inequality hierarchies $d_n$ and $b_n$---and, under the four-variable criterion, the extension hierarchies $e_n(\mathcal S)$ including the one-spine version $e_n(\{S_0\})$---have value $a_n<\delta$ at each
finite cap and limiting value $\delta<5/6$. Thus the five-label
requirement is sharp in each case.
The necessary degeneracy can be located explicitly: in the entire
family, at any all-order book-inequality optimizer, \eqref{eq:transfer}
and $nx_1\le\delta$ for every $n$ give $x_1=0$. At the first
designated tuple with $C$ third, $\Delta=A=0$ and $P=\delta$.
This holds even for finite $m$, where the second tuple forces
exactness. Degeneracy alone is therefore not sufficient for delay
at every finite cap.

\section{A projection on which the hierarchies agree}\label{sec:graph}

We now change the input. The fixed data arise from the graph $\Gamma_{63}$ in the numbering of \cite{hs}, with vertex set $ABCDEFG$ and edges
\[
 AB,\ AG,\ BC,\ BG,\ CD,\ CF,\ EF,\ FG .
\]
In the reference table $H_0$, the label $S$ has rank 4 and the largest vertex rank is 7. For $T\subseteq ABCDEFG$, the increment $H_0(S\mid T)$ is zero if $T$ contains an edge and 4 otherwise. This explains the graph designation. The additional auxiliary ranks below are part of the specified instance; the graph alone does not prescribe them. We draw no conclusion about the optimal information ratio of $\Gamma_{63}$, and the bounds of \cite{hs} for this graph are not used. The lowercase labels $f$ and $g$ are auxiliary labels, not the participants $f,g$ of \cite{hs}.

\subsection{Input and results}
Use the core $ABCDEFGSXYZWUVHJR$ and adjoin $f$, optionally also $g$. Fix the whole core to $H_0$. On every subset of $DEGFSRf$ impose rank invariance under the simultaneous transpositions $(S\ R)(F\ f)$. When $g$ is present also impose $(S\ R)(G\ g)$ on subsets of $BDFGSRg$. Charge the maximum absolute deviation from $H_0$ on 1,270 specified sets containing only $f$ among the added labels and, in the larger problem, on another 1,226 containing only $g$. Sets containing both are uncharged.

Here \emph{projection} refers to restricting a larger rank table constructed in an earlier computation for $\Gamma_{63}$ to the 19 labels $ABCDEFGSXYZWUVHJRfg$ (or to the 18 labels obtained by omitting $g$); the nine labels $X,Y,Z,W,U,V,H,J,R$ and the added labels $f,g$ are auxiliary variables from that table. For precision, the first table in \texttt{checks/gamma/data/points.xz} gives $H_0$ and \texttt{charged.txt} in the same directory lists the charged sets. The bits, from least to most significant, are $ABCDEFGSXYZWUVHJRfg$. The file contains four consecutive arrays of $2^{19}$ unsigned little-endian 16-bit integers in subset order, with ranks multiplied by 56. Restrict the tables and the charge list to omit $g$ in the smaller projection. The charged list records the single-addition subsets on which two source tables of the earlier computation agree. Neither the origin of the larger table nor the selection of the charged list enters the proofs below; Theorem~\ref{thm:graph} is a statement about the explicit instance defined by these two files (uncompressed \texttt{points.xz} SHA-256 \texttt{d03d52773bfc6896233feb821faa2110179c9c8bc02cbe53057a428b5dab36b6}; \texttt{charged.txt} SHA-256 \texttt{8344fe5864a2adedc8942b89063ed983932c246a118629f0b859618672dc2f5c}).

\begin{theorem}\label{thm:graph}
On both projections the grouped Ingleton cost is $1/4$, and
\[
 d_n=b_n=
 \begin{cases}
 0&n=1,2,\\
 1/43&n=3,\\
 1/32&n=4,\\
 (4n-10)/(57n)&5\le n\le11,\\
 (3n-8)/(42n)&n\ge12 .
 \end{cases}
 \qquad d_\infty=b_\infty=1/14 .
\]
In particular no finite cap is exact, and the gap for $n\ge12$ is $4/(21n)$.
\end{theorem}

We will prove a scalar characterization that also handles arbitrary selections. Let $\FF$ be a collection of shapes, $\JJ$ a set of cross orders and $B_s=s^2+6s+2$. Principal orders can be included as horizontal shapes.

\begin{proposition}\label{prop:scalar}
For these selections the minimum on either projection is the least $d\ge0$ for which some $0\le y\le1$ satisfies
\begin{align}
 M_J y &\le 1+2Z_J+2(Y_J+1)d &&(J\in\FF),\label{eq:scalar1}\\
 sy&\le2,\qquad s(1-y)\le1+B_sd &&(s\in\JJ).\label{eq:scalar2}
\end{align}
The same statement holds for the ten-label relaxation given below.
\end{proposition}

\subsection{Necessity on ten labels}
Keep only $CDEFGSXVRf$, charge $CFf,XVf$ against $20,13$, respectively, and fix the 24 core ranks in the following table.
\begin{center}
\begin{tabular}{rlrl}
\toprule
Rank & Sets & Rank & Sets\\ \midrule
5 & $D$ & 12 & $CDSX$\\
6 & $DV$ & 13 & $ESX,FSX$\\
7 & $F$ & 14 & $CF,CFSX,CESX,EFSX,EFX$\\
9 & $FX$ & 15 & $EFG,EFGS,DESX,CDEFSX,CEFSX$\\
10 & $DF,EG$ & 18 & $DEFG$\\
11 & $EGV,DEX,CSX$ & 22 & $DEFGR$\\
\bottomrule
\end{tabular}
\end{center}
The five additional equalities
\[
 (H(f),H(Df),H(EGf),H(DEGf),H(DEGSf))=(7,10,15,18,22)
\]
come from the exchanges with $F,DF,EFG,DEFG,DEFGR$, respectively. These are the only background constraints beyond polymatroidality in this relaxation.

Write $x_T=H(Tf)$, $q=20-x_{CF}$, $v=13-x_{XV}$, $t=x_{CF}$ and $z=x_{DESX}$. For $T\subseteq T'$ diminishing returns gives $x_{T'}-x_T\le H(T')-H(T)$. Thus $t=x_{CFSX}$ and $z=x_{CDEFSX}\ge t$. Adding to $Df$ or $EGf$ at most the corresponding core increments and applying submodularity gives
\begin{align*}
 x_{CSX}&\le x_{CDSX}\le10+12-5=17,\qquad x_{DEX}\le10+11-5=16,\\
 x_F&\le x_{DF}+x_{EFG}-x_{DEFG}\le15+20-22=13,\\
 x_{FX}&\le13+9-7=15,\qquad x_{FSX}\le15+13-9=19,\\
 x_V&\le x_{DV}+x_{EGV}-x_{DEGV}\le11+16-18=9,\\
 x_X&\ge x_{XV}+7-x_V\ge11-v.
\end{align*}
Here $x_{DEFG}=x_{DEFGS}\ge x_{DEGS}=22$ because $EFG$ and $EFGS$ have equal ranks. Applying submodularity to $CESXf,CDSXf$, and then to $DEXf,ESXf$, gives
\[
 x_{CESX}\ge x_{CSX}+z-17,\qquad x_{EX}-x_{ESX}\le16-z .
\]

Use $U=(C,F;f,E\mid SX)$, $W'=(C,F;E,f\mid SX)$ and $L'=(CS,f;F,E\mid X)$. The correction triple on $W'$ is $(0,0,2)$. Expanding the ranks gives
\begin{align*}
 Q_{L'}&=x_{CSX}+x_{FX}-x_X-t\le1+q+v,\qquad
 P_U=Q_{L'}-I(F;S\mid Xf),\\
 Q_U&=x_{FSX}+1-t,\qquad R_U=R_{L'}=x_{CSX}+3-t,\qquad P_{L'}=x_{FX}+5-t,\\
 \Delta_U&=\Delta_{W'}=x_{CSX}+x_{FSX}+3-t-x_{ESX},\\
 \Delta_{L'}&=x_{FX}+x_{CSX}+3-t+x_{EX}-x_{CESX}-x_X.
\end{align*}
Hence $Q_U,R_U,P_{L'},R_{L'}\le q$ and
\[
 \Delta_U+\Delta_{L'}\le90-2t-2z-x_X\le-1+4q+v .
\]
Put $y=-\Delta_U$. With $q,v\le d$, the shape row at $U$ has $B=2$, $A\le2d$, $P_U\le1+2d$, giving \eqref{eq:scalar1}. At $W'$ the cross test distinguishing $R$ gives $sy\le2$. At $L'$ the one distinguishing $Q$ gives
\[
 0\le s(-1+y+5d)+1+2d+2T_s d ,
\]
as required by \eqref{eq:scalar2}. Clipping $y$ to $[0,1]$ preserves all inequalities.

\subsection{Finite verification of the upper witnesses}\label{sec:finite}
The arrays after $H_0$ are $H_1,H_M,H_I$. We detail the computational part of the proof so that it can be repeated by direct integer arithmetic.
The checker verifies the core, both exchanges, the ten-label data, and costs $0,0,1/14,1/4$ for $H_0,H_1,H_M,H_I$, respectively. For each table it checks normalization, every one-element increment and all 22,413,312 elemental submodularity squares. The latter compare $H(Ti)+H(Tj)$ with $H(T)+H(Tij)$ for $i,j\notin T$, $i\ne j$. They imply submodularity by telescoping.

For the first three tables take the flats of their sum. A flat is a set with strictly positive increment for every missing label. Closing a set adds all its zero-increment labels. Since each increment is nonnegative, a zero increment in the sum is zero at every vertex and remains zero on supersets. Thus closing $K$ and each $G_iK$ in this sum preserves every union rank used by every mixture. If two closed groups now share a label outside $K$, add it to $K$ by Lemma~\ref{lem:reduce}\textup{(i)} and repeat closure. The conditioner strictly grows at each such step. This procedure preserves any violation, and preserves simultaneous negative gaps at two vertices if they occur. At termination the four larger flats meet pairwise exactly in the closed conditioner.

The scan enumerates each conditioner flat and each pair of strictly larger flats $a,b$ meeting in it. It omits a pair with $I(a;b)=0$ or $ab$ of full rank. For the latter exclusion use
\[
 \Delta=I(c;d\mid a)+I(c;d\mid b)+I(a;b\mid cd)-I(c;d\mid ab).
\]
For the remaining pairs, each of $c,d$ must meet $a,b$ only in the conditioner and satisfy $I(a;b\mid c)<I(a;b)$ and $I(a;b\mid d)<I(a;b)$, respectively. Among these candidates compare all pairs meeting in the conditioner. Swaps within either pair give the same gap. The last table is scanned on its own flats.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Table & Search flats (sum for first three) & Final comparisons & Negative gaps\\ \midrule
$H_0$ & 3,289 & 563,177,060 & 1\\
$H_1$ & 3,289 & 600,338,822 & 2\\
$H_M$ & 3,289 & 771,274,004 & 156\\
$H_I$ & 3,248 & 724,753,365 & 0\\ \bottomrule
\end{tabular}
\end{center}

For $H_M$ the checker evaluates both orders of the second pair and all three distinguished corrections at each negative comparison. In each case $q'=P+Q+R-j>0$ and the quadratic $s\Delta+j+T_s q'$ is nonnegative at $s=\max(1,\lfloor-\Delta/q'\rfloor)$. This is a minimum over positive integers by first differences. There are 936 checks, of which 110 are tight. At every negative comparison of $H_0$, $H_1$ and $H_M$ the checker verifies $2\Delta+A+B\ge0$, hence $\Delta+A+B\ge-\Delta>0$. By Lemma~\ref{lem:reduce}\textup{(ii)}, the bound $\Delta+A+B\ge0$ holds at all tuples of these three tables and of every convex combination of them. Together with the principal tests (the case $j=P$ of the 936 checks), Lemma~\ref{lem:transfer} gives all book rows at $H_M$. The scan proves all Ingleton tests at $H_I$.

\subsection{Attaining the scalar minimum}
The point $(d,y)=(1/14,0)$ satisfies \eqref{eq:scalar1}--\eqref{eq:scalar2} since
\[
 B_s-14(s-1)=(s-4)^2 .
\]
Minimize on the resulting compact rectangle and choose the smallest feasible $y$ at minimum $d$. Each lower endpoint $1-(1+B_s d)/s$ is at most $1-14d$, by the same identity and $d\le1/14$. Thus
\[
                    H=yH_0+(1-y-14d)H_1+14dH_M
\]
is a convex combination of cost at most $d$. By linearity and Lemma~\ref{lem:reduce}\textup{(ii)}, the only possible failures after reduction are the three comparisons negative at $H_0$ or $H_1$. Evaluating at the three vertices gives the following affine data, with $\gamma=-1+y+5d$. The first row corresponds to $H_0$'s exceptional comparison and the others to $H_1$'s; the first two rows are the tuples $U$ and $L'$ of Subsection~6.2 after closure in the sum (the label $U$ joins the group of $F$) and a swap of the first two groups.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Tuple & $\Delta$ & $(P,Q,R)$ & After swapping last two groups\\ \midrule
$(FU,C;f,E\mid SX)$ & $-y$ & $(1+2d,d,d)$ & $(0,2,0)$\\
$(f,CS;F,E\mid X)$ & $\gamma$ & $(d,d,1+2d)$ & $(y+3d,d,1+y+4d)$\\
$(f,CS;ER,F\mid X)$ & $\gamma$ & $(y+3d,4+d,1+y+4d)$ & $(d,d,1+2d)$\\
\bottomrule
\end{tabular}
\end{center}
The first written ordering gives exactly \eqref{eq:scalar1}. All others have $\Delta+A\ge0$, so every shape passes. The first comparison's cross tests either receive a correction at least $T_s\ge s$ or require $sy\le2$. In the last two comparisons the coordinatewise smallest triple is $(d,d,1+2d)$. Distinguishing its largest entry gives the second inequality in \eqref{eq:scalar2}. Swapping the first two groups just permutes the cross placements. This proves sufficiency on 19 labels. Restricting the same witnesses gives both smaller cases and proves Proposition~\ref{prop:scalar}.

\subsection{Elimination and common caps}
If $\JJ$ is empty then $d=y=0$ is feasible. Otherwise write $N=\sup\JJ$, $2/\infty=0$. Comparing each lower endpoint for $y$ against every upper endpoint gives the maximum of zero and the nonempty suprema
\begin{equation}\label{eq:maxes}
 \sup_{s\in\JJ}\frac{s(1-2/N)-1}{B_s},\qquad
 \sup_{\substack{s\in\JJ\\J\in\FF}}
 \frac{s(M_J-1-2Z_J)-M_J}{M_J B_s+2s(Y_J+1)}.
\end{equation}
At a common cap, horizontal shapes impose $ry\le1+(r^2+r+2)d$ for $1\le r\le n$. Each extra cell adds $w_{kl}(-y+2(k+1)d+2l)\ge0$ when $l\ge1$, so all other shapes are redundant for this scalar system. Thus $d_n=b_n$. For $n\le4$ one obtains $0,0,1/43,1/32$ by substituting $M_J=r,Y_J=T_r,Z_J=0$ into \eqref{eq:maxes} and maximizing over $1\le r,s\le n$. For $n=3,4$ the winning pair is $r=s=n$.

For $n\ge5$ let $y=2/n$ and take the first supremum as $d$ for the scalar feasibility test. When $n\ge6$, $d\ge(n-3)/B_n\ge1/n^2$, so $ry\le1+r^2/n^2$. At $n=5$, $d\ge2/57$ gives horizontal slack at least $(10r^2-104r+305)/285>0$. The forward difference of the first expression in \eqref{eq:maxes} as a function of $s$ has the sign of
\[
           2s+7-(1-2/n)(s^2+s-2).
\]
It is positive through $s=3$. At $s=4$ it equals $36/n-3$, and it is negative for $s\ge5$ when $n\ge6$. Thus the maximizer is 5 through cap 11, then 4, with a tie at 12. At infinity $y=0$ and the maximum of $(s-1)/B_s$ is $1/14$ at 4. This gives the two hierarchies in Theorem~\ref{thm:graph}.

\subsection{An explicit Ingleton certificate}
For the full core and the $f$ exchange let $\sigma=(S\ R)(F\ f)$, $E_T=H(T)-H(\sigma T)$ on its stated domain, and $V'=(f,F;EGUHJ,X)$ with empty conditioner. With the core ranks substituted we obtain
\begin{align*}
 &79-H(CDEf)-2H(CFf)-H(CESXf)\\
 &\quad=\Delta_U+\Delta_{L'}+\Delta_{V'}+2H(D\mid CSXf)\\
 &\qquad+I(F;f\mid D)+I(X;f\mid DE)+2I(C;f\mid DS)+I(F;f\mid DS)\\
 &\qquad+I(X;f\mid FSU)+I(F;f\mid EGUHJ)+I(D;G\mid Ff)+I(D;S\mid EXf)\\
 &\qquad+I(D;G\mid FSUf)+2I(D;E\mid FGSUf)\\
 &\qquad+E_f+2E_{DEGSf}+3E_{DFR}+2E_{EFG}+E_{DEF}+E_{DF}.
\end{align*}
For a direct check expand the terms and replace $H(Tf)$ by $H(\cl(T)f)$, using closure in the fixed core. Diminishing returns justifies this replacement for every competitor. The code verifies cancellation of every variable coefficient and the constant 79. The right side is nonnegative under grouped Ingleton and the exchanges. The three displayed ranks are charged against 20 each. Hence $4d\ge1$, and $H_I$ attains equality in both full-core projections. This finishes Theorem~\ref{thm:graph}. Call a \emph{row} one selected inequality evaluated at one tuple.

\begin{corollary}
For the selections of Proposition~\ref{prop:scalar}, a finite list of individual selected rows determines the value exactly if and only if $\JJ$ is bounded. A positive finitely determined value requires exactly two rows.
\end{corollary}
\begin{proof}
For bounded $\JJ$, a positive candidate in the second supremum of \eqref{eq:maxes} needs $2Z_J<M_J$. If the horizontal length is $r$, then $Z_J\ge M_J-r$ and $Y_J\ge T_r$. Thus $M_J<2r$ and the candidate is at most $2/r$. For bounded $r$ only finitely many shapes remain since $|J|\le M_J$. Every positive maximum is attained, and its endpoint comparison uses two actual rows of the lower proof. Zero needs none. A single row cannot give positive cost because its gap cannot be negative at both $H_0,H_1$. Otherwise simultaneous closure and overlap reduction by Lemma~\ref{lem:reduce}\textup{(i)} would yield a common negative comparison, contrary to the disjoint lists above. This also applies on restrictions.

For unbounded $\JJ$ one must have $y=0$ and the value is $d_*=\max_{s\in\JJ}(s-1)/B_s>0$. The maximum exists since the tail tends to zero. For any finite sublist, enlarge it to all groupings of its finitely many templates. At $d_*$ a sufficiently small $y>0$ makes all their inequalities \eqref{eq:scalar1}--\eqref{eq:scalar2} strict. Decrease $d$ slightly and apply Proposition~\ref{prop:scalar}. Thus no finite sublist suffices. The count concerns individual placements of the given templates, excluding any additional limiting implications.
\end{proof}

\section*{Verification}
The computational proof in Section~\ref{sec:graph} uses exact certificate data and an exhaustive scan. The other arguments are mathematical proofs; finite examples and negative controls are checked separately. The accompanying Lean development verifies closure of book extensions under grouped contraction, pullback and nonnegative combination. The four-variable sufficiency theorem is an external result from \cite{donley} (\texttt{BookConjecture.conjecture9Literal} in \texttt{lean/BookConjecture/Final.lean}). We rebuilt that v1.7.0 archive locally with its pinned Lean~4.19.0 toolchain and Mathlib revision \texttt{c44e0c8} (all 31 modules compiled, with \texttt{conjecture9Literal} depending only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}), and checked its formal statement against \cite[Definition~8 and Conjecture~9]{book}; independent human expert review and peer review of that deposit remain pending. The formal checks do not constitute a formalization of the entire paper. See \texttt{README.md} and \texttt{lean/EXTERNAL-STATEMENT.md} for commands, checksums and scope.

\section*{Use of AI tools}
AI tools assisted with literature searches, proof search, mathematical derivations, implementation, formalization and drafting. The author directed the work and is responsible for the mathematical claims. The verification statement above specifies the scope of the formal proofs and computational checks.

\appendix
\section{Arbitrary shape selections in the five-label construction}\label{app:shapes}

Return to the admissible parameters of Section~\ref{sec:construction}. Suppose we select any family $\FF$ of shapes in addition to the two order sets. Put
\[
 \ell_J=\frac{\delta(1+Z_J)}{M_J},\qquad
 v_J=\frac{u+\min\{\alpha Y_J+\beta Z_J,\ \beta Y_J+\alpha Z_J\}}{M_J}.
\]
\begin{proposition}\label{prop:choice}
With $\inf\varnothing=+\infty$, the exact cost is
\begin{equation}\label{eq:choice}
 \max\left\{a_{\sup(\PP\cup\JJ)},\ \delta-\inf_{J\in\FF}\ell_J,\
             c_2-\inf_{J\in\FF}v_J\right\}.
\end{equation}
\end{proposition}
\begin{proof}
The designated tuples and \eqref{eq:triples} give $x_1\le\ell_J$ and $x_2\le v_J$. In the opposite orientation the first term needs $x_1\le\delta Y_J/M_J$, automatic for $x_1\le\delta$. The minimum in $v_J$ accounts for both orientations of the second term. The bound $G_\infty(\tau)\le u$ implies $v_J\ge\tau$ for every $J$, including the reversed orientation by transposing the cells. Thus \eqref{eq:choice} lies in $[0,\delta]$. Equations~\eqref{eq:transfer} and \eqref{eq:path} give necessity and sufficiency, respectively, using the order calculation of Proposition~\ref{prop:profile}.
\end{proof}

For \eqref{eq:parameters} with $m\ge3$, the equality $v_J=\tau$ holds exactly when $J$ contains $\Sigma_m$ from \eqref{eq:shape} and contains no cell with $(k+1)\alpha+l\beta>\tau$. Indeed the forward orientation must collect every positive contribution to $G_\infty(\tau)$ and no negative signed contribution. In the reverse orientation the transposed bound is at least $\tau+\beta-\alpha>\tau$. A shape reaching equality therefore needs at least $m+h$ cells. The shape $\Sigma_m$ alone works, at just the second designated tuple.

Assume $\alpha>0$, as in \eqref{eq:parameters}. The criterion for $v_J$ then also controls infinite selections: for every bound $\kappa>0$ there are only finitely many shapes with $v_J\le\kappa$. In either orientation thresholds are at least $(k+l+1)\alpha$. The total weight below any fixed diagonal is bounded. If the weighted mean is at most $\kappa>0$, at most half the mass can be above threshold $2\kappa$. The mass and hence the size of $J$ are bounded, leaving finitely many down-sets. In particular, when $\alpha>0$, if $\inf_{J\in\FF}v_J=\tau$ then some shape attains the infimum. Formula~\eqref{eq:choice} also allows equality from unbounded orders or from $\inf_{J\in\FF}\ell_J=0$.

No full triangle attains $v_J=\tau$ for $m\ge3$. It either misses $(m-1,0)$ or contains $(0,2)$, whose cost $\alpha+2\beta$ exceeds $\tau$. Moreover $\ell_{D_s}\ge2\delta/3$ by \eqref{eq:moments}. Thus all full triangles together with any finite order sets give a strict gap to $\delta$. At $m=2$ the support $\Sigma_2$ is itself a full triangle.

\subsection{The last few caps}
For fixed $j\ge1$ write $n=m-j$, $\mu_n=n+T_h$ and $\theta=(h+1)\alpha-(\tau-\beta)$. Along \eqref{eq:parameters}, for all sufficiently large $m$,
\[
 \delta-b_{m-j}
 =\min\left\{\frac{\alpha T_j}{\mu_n},
       \frac{\alpha T_j+(h+1)\theta}{\mu_n+h+1}\right\}
 \sim j(j+1)m^{-10/3}.
\]
Indeed $h\sim m^{2/3}$ and all positive cells in row $l=1$ fit. The deficit missing from the axis at $\tau$ is $\alpha T_j$. Raising the argument by $\alpha T_j/\mu_n=o(\alpha)$ already suffices. On this interval no higher row contributes, since $\beta\sim\tau$ and $\alpha=o(\tau)$. At most one extra cell of row $l=1$ can enter, at increment $\theta$ with weight $h+1$. Thus the increase at increment $z$ equals $\mu_n z+(h+1)[z-\theta]_+$. Solving gives the displayed minimum, smaller than $\delta/n$ eventually. Both bounds $\alpha T_j/(\mu_n+h+1)$ and $\alpha T_j/\mu_n$ have the claimed equivalent since $\mu_n\sim m^{4/3}/2$.

\subsection{Reducing the fixed data}\label{subsec:reduce}
For the conclusions about values and cutoffs in Theorem~\ref{thm:main}, 21 fixed ranks suffice if the full rank is left free. In increasing bit order $X,C,D,Y_1,Y_2$, retain the masks
\[
 1,3,5,7,9,10,11,13,15,17,18,19,20,21,23,24,25,26,27,28,29 .
\]
Charge only mask 6. Expanding the two conditional informations in \eqref{eq:transfer}, the three designated gaps and the first two rows of \eqref{eq:triples} uses only these masks and $6,14,22$ if the second tuple omits $P$ with $D$ third. That omitted term is unnecessary for full caps because the forward deficit already gives the lower bound. The three variable coordinates still define $x$ by \eqref{eq:free} for these lower tests, and the upper witnesses are unchanged. Add mask 12 for arbitrary selections in Proposition~\ref{prop:choice} and mask 31 if the total rank must be fixed. The same 21 fixed ranks suffice for Theorem~\ref{thm:extension}: the two contractions use only the indicated lower tests and the extensions of the upper witnesses are unchanged. We make no minimality assertion for these counts.

\section{Local stability within the three-parameter family}\label{app:stability}

Let $H_*$ be the reference in \eqref{eq:H} at $\tau=\alpha=\beta=0$. Its profile satisfies
\[
 t_n^*=u/C_n,\qquad b_n^*=\max\{a_n,\delta-t_n^*\}<\delta .
\]
This is a second example with no finite exact cap. Call $\rho$ the \emph{radius} of $H^0$, defined as the maximum absolute difference between $H^0$ and $H_*$ on the 28 fixed sets and $CD$. On sets containing $Y_2$ the difference is zero. Otherwise, with $S'=S\cap XCD$, it is
\[
 \alpha\ind_{\{C\in S\}}+\beta\ind_{\{D\in S\}}
 -\tau\ind_{\{Y_1\in S\}}\big(W(S'Y)-W(S')\big).
\]
The increment lies in $[0,2]$. Evaluating at $Y_1$ and $CD$ proves the exact formula
\[
                         \rho=\max(2\tau,\alpha+\beta).
\]
Including the two uncharged triples leaves it unchanged. The value $2\tau$ occurs only at the singleton $Y_1$; on all other sets the difference lies in $[-\tau,\alpha+\beta]$. If the comparison is restricted to the 21 fixed sets of Subsection~\ref{subsec:reduce} and $CD$, then $\rho=\max(\tau,\alpha+\beta)$, the radii in Theorem~\ref{thm:radii} are halved, and both moduli in Theorem~\ref{thm:moduli} are asymptotic to $\tfrac12r\log_2(1/r)$.

\begin{theorem}\label{thm:radii}
Among admissible inputs of \eqref{eq:H} with first exact cap $m$, the radii are precisely
\[
 \{1\}\quad(m=2),\qquad
 \left[\frac{2u(m+1)}{2^{m+1}-m-2},\,\frac{2}{m-1}\right)
 \quad(m\ge3).
\]
Every rational radius in the range has a rational realization.
\end{theorem}
\begin{proof}
A finite exact cap requires $G_\infty(\tau)=u$ by Proposition~\ref{prop:profile}. Thus $\tau>0$ and $\alpha>0$ by \eqref{eq:admissible}. Conversely this equality suffices, since the strictly positive contributions then have finite support. The axis contributes at most $1/2$ by \eqref{eq:admissible}, so $\tau>\alpha+\beta$ and $\rho=2\tau$. The cheapest cell of diagonal $k+l=j-1$ has cost $j\alpha$. Thus
\[
 m=\lceil\tau/\alpha\rceil-1\ge2,\qquad
 \tau/(m+1)\le\alpha<\tau/m.
\]
Set $K_m=2^{m+1}-m-2$. Summing by diagonals gives
\[
 u\le\sum_{j=1}^m 2^{j-1}\tau\left(1-\frac{j}{m+1}\right)
       =\frac{\tau K_m}{m+1}.
\]
Also $1/2\ge m\tau-\alpha T_m>(m-1)\tau/2$. For $m=2$ the additional constraint $\tau\le1/2$ gives the singleton, realized by \eqref{eq:parameters}.

Conversely take an allowed $2\tau$ for $m\ge3$ and set
\[
 \alpha=\begin{cases}\tau/(m+1)&\tau\le1/m,\\
 (m\tau-1/2)/T_m&\tau>1/m.
 \end{cases}
\]
Then $m\alpha<\tau\le(m+1)\alpha$ and the axis maximum $m\tau-\alpha T_m$ is at most $1/2$. When $\beta=\alpha$ the sum at $\tau$ is affine on each interval, by diagonal summation. Its values at the three endpoints, including the excluded endpoint by continuity, are
\[
             u,\qquad K_m/[m(m+1)],\qquad K_{m-1}/[(m-1)m].
\]
All are at least $u$ because $K_j\ge u j(j+1)$ for $j\ge2$ by induction. At $\beta=\tau-\alpha$ only the axis contributes. Continuous interpolation in $\beta$ gives value $u$ with $\alpha+\beta\le\tau$. For rational $\tau$ this piecewise affine function has rational breakpoints and coefficients, giving a rational solution.
\end{proof}

Define two pointwise moduli at $H_*$ over admissible inputs by
\[
 \omega(r)=\sup_{\rho\le r}\sup_{n\ge1}|b_n-b_n^*|,\qquad
 \omega_f(r)=\sup_{\substack{\rho\le r\\\text{some finite exact cap}}}
                    \sup_{n\ge1}|b_n-b_n^*|.
\]
\begin{theorem}\label{thm:moduli}
As $r\downarrow0$,
\[
 \omega(r)=\tfrac12r\log_2(1/r)+O(r),\qquad
 \omega_f(r)\sim\tfrac14r\log_2(1/r).
\]
Along \eqref{eq:parameters}, as $m\to\infty$, $\sup_n|b_n-b_n^*|\sim(\log_2m)/(2m)$.
\end{theorem}
\begin{proof}
Dropping the positive part gives a lower bound on $G_n(t)$, and $G_n(t)\le C_nt$ for $t\ge0$. Applying \eqref{eq:moments} yields
\begin{equation}\label{eq:momentbound}
 0\le t_n-t_n^*\le\frac{Y_n\alpha+Z_n\beta}{C_n}
 \le \frac12\left(n-1+\frac n{C_n}\right)(\alpha+\beta)
 \le \frac n2(\alpha+\beta).
\end{equation}
The middle inequality uses $Y_n\ge Z_n$ and $\alpha\le\beta$. By Proposition~\ref{prop:profile} the profile difference is at most
$|\tau-(t_n-t_n^*)|\le\max\{\tau,t_n-t_n^*\}$.
Put $L_r=\log_2(1/r)$ and $n_r=\lceil L_r\rceil$. For $n\le n_r$ apply \eqref{eq:momentbound}, giving at most $\tfrac12(L_r+1)(\alpha+\beta)$. For $n>n_r$ use $t_n\le t_{n_r}=t_{n_r}^*+(t_{n_r}-t_{n_r}^*)$ and $t_{n_r}^*=O(r)$. We have $\tau\le r/2$ and $\alpha+\beta\le r$. A finite exact cap implies $\alpha+\beta<\tau\le r/2$ by Theorem~\ref{thm:radii} and its proof. These give $\omega(r)\le\tfrac12 rL_r+O(r)$ and the upper constant for $\omega_f$.

For the matching lower bound on $\omega$ with $O(r)$ error, take $\tau=0$ and $\alpha=\beta=r/2$. Write the root $t_\infty$ of $G_\infty(t)=u$ as $(r/2)(J+\vartheta)$ with integer $J\ge0$ and $0<\vartheta\le1$; summing by diagonals gives $u=G_\infty(t_\infty)=(r/2)\bigl[(1+\vartheta)2^J-J-1-\vartheta\bigr]\le r2^J$, so $t_\infty\ge\tfrac12 r(L_r-1)$. At $n=2\lceil L_r\rceil$ we have $t_n=t_\infty$ and both profiles take their second branches, giving $|b_n-b_n^*|=t_\infty-u/C_n=\tfrac12 rL_r+O(r)$.

For $\omega_f$, take $n=\lfloor L_r-2\log_2 L_r\rfloor$. Then $n\sim L_r$, and $t_n^*\asymp rL_r^2$ exceeds $nr$, an upper bound for every cell cost. All cells contribute at the root, so the first upper bound in \eqref{eq:momentbound} is exact. Also $t_n=O(rL_r^2)=o(1/n)$, hence both profiles take their second branches. Their absolute difference equals
\[
             \left|\frac{Y_n\alpha+Z_n\beta}{C_n}-\tau\right|.
\]
Both moment ratios are asymptotic to $n/2$. Use \eqref{eq:parameters} with $m=\lceil2/r\rceil$. Then $\rho=2/m\le r$, $h\sim m^{2/3}$, $\alpha=o(1/m)$ and $\beta\sim1/m\sim r/2$. This proves the lower bound for $\omega_f$, and setting $r=2/m$ gives the last assertion.
\end{proof}
Thus each fixed cap is Lipschitz at this input by \eqref{eq:momentbound}, while the map to the full sequence with the supremum norm is not; along \eqref{eq:parameters} the convergence to $(\log_2m)/(2m)$ is slow, with relative error of order $(\log\log m)/\log m$ (the ratio to the leading term is about $0.69$ at $m=10^6$).

The rate $r\log(1/r)$ has the same source as the $O(\epsilon\log\epsilon^{-1})$ stability bound for the Ingleton inequality \cite[Theorem~C and Remark~4]{mr}, its explicit form $-(3k/2^k)I(x;y)$ \cite[Theorem~10]{csstab}, and the excluded region $y\ge(2-o(1))x/\log(1/x)$ \cite[Theorem~2 and Lemma~3]{csrs}: each follows by optimizing the index in the full-triangle rows of Dougherty, Freiling and Zeger \cite[Theorem~10]{dfz}, whose leading coefficient $2^n-1$ is exponential while both correction coefficients are of order $n2^{n-1}$. Inverting the last bound gives $x\le(\tfrac12+o(1))y\log_2(1/y)$, the constant of $\omega$; our statement concerns completion costs in the family \eqref{eq:H}, where this rate is attained, whereas attainment by almost entropic points remains open \cite[Remark~3]{mr}, \cite[Section~6]{csrs}.

\section{A distinct family with common finite histories}\label{app:query}

Replace $U_1$ in \eqref{eq:H} by $\delta(r_{XYC}+r_{XYD})$. All other definitions, including the single charge, are unchanged. Define the \emph{history} of an input up to cap $N$ as the tuple $(b_1,\dots,b_N)$ of full-cap costs, and put $\varepsilon_n=\delta/C_n=\delta/(2^n-1)$. The first correction triple is now $(\delta,0,0)$ in both orientations. In particular, the response is $D(\PP,\JJ)=a_{\sup\PP}$ in this appendix. The cross series by itself has zero cost even at all orders. The infinite minima and Ingleton cost remain $\delta,\delta,5/6$.

\begin{proposition}\label{prop:query}
For arbitrary selections of orders and shapes the answer in this variant is
\begin{equation}\label{eq:query}
 \max\left\{a_{\sup\PP},\ \delta-\inf_{J\in\FF}\frac{\delta}{M_J},\
                  c_2-\inf_{J\in\FF}v_J\right\}.
\end{equation}
No deterministic procedure with access only to these exact scalar answers and the grouped Ingleton minimum can decide whether there exists a finite exact cap and terminate on every input of the family. Queries may be adaptive and may use infinite selections.
\end{proposition}
\begin{proof}
Each first-term shape requires $M_J x_1\le\delta$. A cross test allows at least $T_s\delta/s$ in the first term and $T_s u/s$ in the second because the principal correction retains coefficient $T_s$. These bounds are at least $\delta$ and $u$, respectively, while $c_2\le u$. The proof of Proposition~\ref{prop:choice} now gives \eqref{eq:query}.

Run a purported procedure at $\tau=\alpha=\beta=0$. Here $b_n=\delta-\varepsilon_n$ since the largest mass at cap $n$ is $C_n$ and $u>\delta$. No finite cap is exact. If a query contains shapes of unbounded mass, the second term in \eqref{eq:query} forces $\delta$ on every input. For a nonempty family of bounded mass let $M=\max_{J\in\FF}M_J$. Whenever $\tau\le(u-\delta)/M$, we have $v_J\ge u/M$, so the last term cannot change the answer. Empty families impose no condition.

A terminating run makes only finitely many queries. Choose $m$ in \eqref{eq:parameters} so large that $1/m$ satisfies all the resulting bounds. The answers coincide, hence the run and output coincide. Yet this input has first exact cap $m$ by the second term of the rank construction, since $G_n(\tau)=u$ first at $m$ and the first term has positive tolerance at every finite cap. This proves the impossibility for the stated access model. An algorithm given the actual ranks can distinguish the inputs.
\end{proof}

\begin{theorem}\label{thm:prefix}
There are rational inputs to this variant for every $m\ge2$ and $m=\infty$ with
\[
 b_n=\begin{cases}
 \delta-\varepsilon_n & n<m,\\
 \delta & n\ge m,
 \end{cases}
 \qquad \varepsilon_n=\frac{\delta}{2^n-1}.
\]
The finite input length is $\Theta(\log m)$.
\end{theorem}
\begin{proof}
At infinity use $\tau=\alpha=\beta=0$. For finite $m\ge24$ use
\eqref{eq:parameters}. For $2\le m<24$ use the symmetric choice
\[
 \alpha=\beta=u/K_m,\qquad \tau=(m+1)\alpha,\qquad K_m=2^{m+1}-m-2 .
\]
The largest mass at cap $n$ and the second term's deficit give
$b_n=\max\{\delta-\varepsilon_n,\delta+\tau-t_n\}$. Thus, in addition to admissibility and $G_m(\tau)=G_\infty(\tau)=u$, it suffices to prove
\begin{equation}\label{eq:prefix}
               G_n(\tau+\varepsilon_n)\le u\qquad(1\le n<m).
\end{equation}

In the symmetric range, $K_m\ge u m(m+1)$ as above, so $\tau\le1/m$, $\alpha+\beta\le u$ and the axis maximum $T_m\alpha$ is at most $1/2$. Summing by diagonal gives
\[
 G_\infty(\tau)=G_m(\tau)=\alpha\sum_{j=1}^m2^{j-1}(m+1-j)=u .
\]
Every earlier cap omits the last diagonal, of weight times deficit $2^{m-1}\alpha>u/4=\delta$. Increasing the argument by $\varepsilon_n$ adds at most $C_n\varepsilon_n=\delta$.

For $m\ge24$ only \eqref{eq:prefix} remains to check. We have $2\beta\ge\tau$ because $h\le\lceil m^{2/3}\rceil\le(m-1)/2$ and $\tau-\beta\le(h+1)\alpha$. The missing axis terms give
\[
 u-G_n(\tau)\ge \frac{T_{m-n}}{m(m+1)} .
\]
For fixed $n$ this bound increases with $m$, as is seen by factoring it as $(1-n/m)(1-n/(m+1))/2$. It is at least $1/6$ if $m\ge3n$ or $n\le10$, using $(m,n)=(24,10)$ for the latter worst case. Again the total increase is at most $\delta$.

Otherwise $n\ge11$ and $n<m<3n$. The inequality
\[
       6(2^n-1)\ge T_n(n+1)(n+2)
\]
holds at 11 and persists because the ratio of successive right sides is $(n+2)(n+3)/(n(n+1))<2$. The right side is at least $3n(3n+1)$, so $\varepsilon_n\le\alpha$. Since $2\beta\ge\tau$, no row $l\ge2$ contributes up to $\tau+\varepsilon_n$. The remaining two rows have total weight $n+T_{n-1}=T_n$. The increase is at most
\[
 T_n\varepsilon_n\le\frac1{(n+1)(n+2)}
       \le\frac{T_{m-n}}{m(m+1)},
\]
which proves \eqref{eq:prefix}. Finally the asymmetric range has the same denominator bound as before and fixed rank $H^0(XC)=29/2+\alpha$, of reduced denominator at least $m(m+1)/2$. The other finite choices form a fixed finite list.
\end{proof}

Assuming the four-variable book criterion of Subsection~\ref{subsec:fourvar}, the equality $e_n(\{S_0\})=e_n(\mathcal S)=e_n=b_n$ persists throughout this variant for every collection $\mathcal S$ containing $S_0$ (without that assumption, $b_n\le e_n(\{S_0\})\le e_n(\mathcal S)\le e_n$ still holds). In Theorem~\ref{thm:extension} replace the first horizontal lower test by the full triangle, which now forces $C_nx_1\le\delta$; the second contraction is unchanged. The four-label summands pass every cap test at the cost in \eqref{eq:query} for the full cap, so the extension argument applies unchanged. Consequently, under the four-variable criterion, the impossibility in Proposition~\ref{prop:query} persists even with additional queries of the extension costs $e_n(\mathcal S)$ for collections $\mathcal S\ni S_0$, since each of them equals a full-cap scalar query.

For finite $m$ the last gap is $1/[6(2^{m-1}-1)]$, doubly exponentially small in the binary input length. The reduced denominator of $b_{m-1}$ itself has $\Theta(m)$ bits, since the numerator $2^{m-1}-2$ is coprime to $2^{m-1}-1$. This is an output-size statement for explicit rational numbers.

\enlargethispage{4\baselineskip}

\end{document}